\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[margin=25mm,top=23mm,bottom=24mm]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{25,69,111}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={From a three-action calibration to reward recovery in regularized control},pdfauthor={Etsuo Kato},pdfkeywords={inverse reinforcement learning, information costs, potential shaping, experimental design}}
\begin{document}
\begin{center}
{\LARGE\bfseries From a three-action calibration to reward recovery\\[3pt]in regularized control\par}
\vspace{7pt}
{\large Etsuo Kato\par}
{\small 29 December 2026\par}
\end{center}
\begin{abstract}

We study reward identification in finite discounted control with an unknown convex information cost. At a three-action decision with a fixed mean, we vary the reference policy over the positive simplex. If the effective reward contrast stays fixed, agreement with the relative-entropy projections identifies the cost up to a positive scale, subject to a centered symmetry exception. One additional observation with a known bonus determines that scale. Ordinary policies across environments then identify scaled rewards modulo the intersection of the environments' potential shaping spaces. We give an exact criterion when one transition kernel is action independent. For two actions, we compute the conditioning of recovery on a directed cycle and under a uniform reset. At fixed discount the worst-case inverse norm grows linearly with the number of states on the cycle and stays constant under reset. We locate the finite-size crossover between these designs. Finally, consider a recurrent decision with statistic $(-1,0,1)$, target mean zero and zero immediate rewards. Only the middle action returns. The KL projection is optimal for every positive reference of negative mean if and only if the divergence vanishes identically. In that case all feasible laws tie.

\end{abstract}
{\small \textbf{Keywords} --- inverse reinforcement learning, information costs, potential shaping, experimental design.}

\section{Two stages of identification}

A known entropy penalty converts observed action probabilities into linear equations for rewards and values. If the penalty is unknown, one must first justify that conversion. We use a constrained choice experiment for this purpose and remove the constraint for reward recovery. The calibration episode can be separate from the environments used for recovery. We assume that the two stages share the cost shape, meaning that their divergences agree up to a positive factor. Recovery of scaled rewards requires a common scale across the recovery environments. To recover rewards in the units of a calibration bonus, the bonus experiment must also share that scale or have a known scale ratio.

\subsection{Model}

Let $S$ and the nonempty action sets $\mathcal A_x$ be finite. At state $x$ a controller selects a strictly positive probability vector $q$ on $\mathcal A_x$. Write $\mathcal C_x$ for this open simplex, intersected at the calibration node with a specified mean equality. All such sets are nonempty. The reference $p_x$ is known and strictly positive. With $r_x=(r(x,a))_a$, the one-period return is
\[
R_x(q)=q^\top r_x-D_f(q\Vert p_x),\qquad
D_f(q\Vert p)=\sum_a p_a f(q_a/p_a).
\]
The function $f:(0,\infty)\to\mathbb R$ is finite and convex with $f(1)=0$. We make no claim about a separately assigned boundary value at zero. All logarithms are natural and $D_{\rm KL}$ uses $f(t)=t\log t$.

\newpage
An action sampled from $q$ induces the next state through $P(y\mid x,a)$. Write $(Pu)(x,a)=\sum_yP(y\mid x,a)u(y)$. For discount $0<\gamma<1$, the value is the supremum of $\mathbb E_x\sum_{t\ge0}\gamma^t R_{X_t}(q_t)$ over admissible controls. It satisfies
\[
V(x)=\sup_{q\in\mathcal C_x}
\left\{R_x(q)+\gamma\sum_a q_a(PV)(x,a)\right\}.
\tag{1}
\]
Jensen's inequality bounds returns above, and a fixed admissible policy gives a finite lower bound. For two continuation vectors the objective at each fixed $q$ changes by at most $\gamma$ times their sup-norm distance. Taking suprema preserves the bound, giving a contraction as in regularized Bellman theory \cite{GSP}. We assume attainment wherever an optimal law is observed. A terminal decision has zero continuation.

\subsection{Relation to prior work}

Potential shaping \cite{NHR} explains the ambiguity left by an optimal policy. Cao, Cohen and Szpruch \cite{CCS} characterize compatible rewards under entropy regularization and study variation in dynamics and discounts. Rolland et al. \cite{R} give a necessary and sufficient rank test. Constraints and other regularizers can change the compatible set \cite{SK23}. Theorem 2 restates the known recovery criterion using orthogonal projections and known, possibly nonuniform references.

The static classification in \cite[Theorem 1]{I1} includes the calibration result below. We isolate the dynamic hypothesis needed to apply it and give a short derivation from the projection theorem \cite{H}. Our design question follows the tradition of choosing environments to reveal rewards \cite{AS}. Villin et al. \cite{V} study active selection of dynamics to reduce demonstration requirements for transfer. Here we fix the observation designs in advance and analyze the inverse map for full policy data. We compare two explicit transition designs using the geometry of shaping spaces, related to the transfer bounds in \cite{SK24}. Section 5 examines why repeated visits can invalidate the calibration test.

\section{Calibrating the cost}

\subsection{Fixed contrast and the projection criterion}

At state $x_*$ label the actions $-,0,+$. Fix $s=(-\alpha,0,\beta)$ with $\alpha,\beta>0$ and $0\le m<\beta$. We impose $s^\top q=m$ on $q=(q_-,q_0,q_+)$. A negative interior target can be treated by reversing the statistic and exchanging the outer labels. Define
\[
\lambda=\frac{\beta}{\alpha+\beta},\quad \rho=1-\lambda,\quad
v=(\lambda,-1,\rho),\qquad
U_i(p)=r(x_*,i)+\gamma(PV_p)(x_*,i),
\]
where $V_p$ is the value after changing only the reference at $x_*$ to $p$. Let $K(p)=v^\top U(p)$ and let $q^*(p)$ denote the unique minimizer of $D_{\rm KL}(\cdot\Vert p)$ on the slice. It is the normalized tilt $q_i^*(p)\propto p_i e^{\theta s_i}$. The tilted mean increases strictly from $-\alpha$ to $\beta$ since its derivative is the tilted variance.

\textbf{Continuation lemma.} The linear part of (1) on the slice changes only by an additive constant between interventions if and only if $K(p)$ is constant. In particular this holds at a terminal decision, at a node with no possible return and unchanged downstream problem, or when the change in expected continuation is affine in $s_i$.

\textbf{Proof.} Feasible differences span the line generated by $v$, whose orthogonal complement is $\operatorname{span}\{\mathbf1,s\}$. In the no-return case all successor values used at the node are independent of its reference. $\square$

\newpage
\textbf{Projection result used below (\cite[Theorem 1]{H}, all-priors case).} For three distinct sites and one fixed interior mean, suppose $f$ satisfies Section 1 and $q^*(p)$ minimizes $D_f(\cdot\Vert p)$ over the positive slice for every positive $p$. Then $f(t)=c\,t\log t+\kappa(t-1)$ for $c\ge0$ and $\kappa\in\mathbb R$. This implication requires neither uniqueness nor smoothness.

\textbf{Theorem 1 (dynamic specialization of \cite{I1}).} Suppose $K(p)=K$ for all positive $p$. Assume at least one of $m>0$, $\alpha\ne\beta$, differentiability of $f$ at 1, or a known zero contrast $K=0$. The following statements are equivalent.

\begin{enumerate}
\setlength{\itemsep}{0pt}
\item For every positive $p$, the unique optimal action law at $x_*$ is $q^*(p)$.
\item $K=0$ and $D_f=cD_{\rm KL}$ for some $c>0$ on all pairs of positive distributions on every finite alphabet.
\end{enumerate}

\textbf{Proof.} Fix any positive feasible $q$ and set
$p_i=q_i e^{-\theta s_i}/Z$, where $Z=\sum_i q_i e^{-\theta s_i}$. Then $q=q^*(p)$. Optimality along $v$ and the subgradient sum rule for finite convex functions give
\[
K\in\lambda\partial f(q_-/p_-)+\rho\partial f(q_+/p_+)-\partial f(q_0/p_0).
\tag{2}
\]
Put $J=f'_+(1)-f'_-(1)$. For $\theta>0$ the outer log ratios are negative and positive, respectively, since the ratios have $p$-mean one and are strictly ordered. They reverse for $\theta<0$. The middle log ratio is $\log Z$, with derivative $-m$ at zero. As a ratio approaches 1 from either side, monotonicity of the subdifferential forces every selection to converge to the corresponding one-sided derivative.

For $m>0$ the middle ratio approaches 1 from below as $\theta\downarrow0$ and from above as $\theta\uparrow0$. Equation (2) gives $K=\rho J=-\rho J$. For $m=0$, strict Jensen gives $Z>1$ on both sides, hence $K=-\lambda J=-\rho J$. The hypotheses therefore give $K=0$. The linear term is constant on the slice, so the quoted projection result applies. Its affine term cancels in the divergence. With $c=0$ every feasible law would tie, contrary to uniqueness. Conversely, with zero contrast and $c>0$ the objective is a constant minus a positive multiple of KL, proving uniqueness. $\square$

We say that the calibration test passes when statement 1 holds on the specified test set. A rejection means that this exact response requirement fails.

\textbf{Symmetry exception.} If $m=0$ and $\alpha=\beta$, take $J>0$, cost $D_{\rm KL}+J\,\mathrm{TV}$ with $\mathrm{TV}(q,p)=\tfrac12\sum_i|q_i-p_i|$, and terminal rewards $(0,J/2,0)$. At a nonzero tilt the outer differences have opposite signs and the middle difference is positive. The directional derivative of TV along $v$ is $-1/2$, matching $K/J$. At zero tilt its line subdifferential is $[-1,1]$. Strict convexity of KL gives uniqueness throughout. This is the exceptional family in \cite[Theorem 1]{I1}.

\subsection{How many tests suffice?}

The theorem uses an entire response family. No finite set suffices over the stated class. For equal terminal rewards choose $u_0>1$ larger than every tested optimal ratio and add $\max(t-u_0,0)^2$ to $t\log t$. The extra penalty is nonnegative and vanishes at each tested optimum, preserving uniqueness. The modified generator is outside the KL family.

\textbf{Dense tests.} Under the structural assumptions of Theorem 1, optimality on a countable dense subset of the positive simplex and uniqueness at even one tested point suffice for statement 2 of Theorem 1. Indeed, choose a fixed $U_*$ with $v^\top U_*=K$. The continuation lemma allows us to use $U_*$ throughout. For any fixed positive feasible $q'$ the inequality
\[
(q^*(p)-q')^\top U_*\ge D_f(q^*(p)\Vert p)-D_f(q'\Vert p)
\]
extends from the dense set by continuity. The tilt parameter varies continuously by the positive variance derivative, and finite convex $f$ is continuous on its open domain. Thus every projection is optimal. The proof of Theorem 1 uses uniqueness only to exclude $c=0$, for which a single strict test suffices.

\newpage
\textbf{One-sided tests.} Suppose the contrast is fixed and the corresponding projection is uniquely optimal for each positive reference with $p^\top s<m$. By \cite[Theorem 1]{I1} with the full feasible range, the compatible costs are $cD_{\rm KL}+J\,\mathrm{TV}$ with $c>0$ and $J\ge0$. Indeed, the generator term $J\max(u-1,0)$ contributes $J\sum_i\max(q_i-p_i,0)=J\,\mathrm{TV}(q,p)$. For $m>0$ the classification forces $J=K=0$, so this side alone suffices for statement 2 of Theorem 1. For $m=0$ it gives only $K=-\lambda J$. Differentiability at 1 or a known zero contrast still forces $J=0$. Unequal spacings alone do not, because the second relation $K=-\rho J$ in the proof of Theorem 1 comes from the opposite side.

\subsection{Measuring the scale}

Multiplying all unknown rewards and the cost by the same positive number multiplies values by that number and preserves every optimal law. Thus Theorem 1 alone cannot measure $c$. At a terminal node with equal baseline rewards, add a known bonus $\delta\ne0$ to the middle action, retaining the mean constraint. For a single positive reference observe the resulting optimum $q^\delta$. Equation (2) now gives
\[
c=\frac{-\delta}{v^\top\log(q^\delta/p)}.
\tag{3}
\]
Here and below ratios and logarithms of vectors are componentwise. The denominator equals $-\delta/c$ and cannot vanish. This intervention supplies a reward unit. Here $c$ is the bonus experiment's scale. In the following sections $c$ denotes the common recovery scale. When the scales coincide, (3) converts scaled rewards to bonus units. The measurement leaves the additive ambiguity in ordinary demonstrations unchanged.

\textbf{Nonzero contrast.} A response can differ from the ordinary projection and still identify the cost shape. Suppose $K$ is fixed and, for every positive $p$, the observed unique optimum agrees with the maximizer of $q^\top U_*-D_{\rm KL}(q\Vert p)$ on the slice for a fixed $k=v^\top U_*\ne0$. Then \cite[Theorem 3]{I1} gives $D_f=cD_{\rm KL}$ and $K=ck$, with $c>0$ by uniqueness. The all-reference hypothesis includes all the upward tests of that theorem, defined using the prior obtained by multiplying the middle weight by $e^{-k}$ and renormalizing. For this KL response, the observed log contrast is $v^\top\log(q/p)=k$. A known $K$ therefore fixes the scale, as in (3) with $K=-\delta$.

\section{Ordinary demonstrations after calibration}

In $E$ environments we observe complete positive optimal policies $\pi_e$ without mean constraints. The state and action labels and immediate reward vector $r$ are common. The kernels $P_e$, positive references $p_e$ and discounts $0<\gamma_e<1$ are known. A next-state reward whose conditional expectation varies with the kernel falls outside this model. Write $n=|S|$, $M=\sum_x|\mathcal A_x|$, $w=r/c$ and $u_e=V_e/c$. Define $\ell_e\in\mathbb R^M$ and $B_e:\mathbb R^n\to\mathbb R^M$ by
\[
\ell_e(x,a)=\log\frac{\pi_e(a\mid x)}{p_e(a\mid x)},\qquad
(B_e u)(x,a)=u(x)-\gamma_e(P_eu)(x,a).
\]
The image of $B_e$ is the potential shaping space \cite{NHR}, with the sign absorbed into the choice of potential.

\newpage
\textbf{Theorem 2 (projected compatibility criterion, cf. \cite{CCS,R}).} The compatible scaled rewards form
\[
\mathcal W=\bigcap_e(\ell_e+\operatorname{im}B_e)
=\{w:Aw=h\},\qquad
A=\begin{bmatrix}Q_1\\ \vdots\\ Q_E\end{bmatrix},\qquad
h=\begin{bmatrix}Q_1\ell_1\\ \vdots\\ Q_E\ell_E\end{bmatrix},
\tag{4}
\]
where $Q_e$ projects orthogonally onto $(\operatorname{im}B_e)^\perp$. For consistent data, recovery modulo constants is equivalent to $\operatorname{rank} A=M-1$.

\textbf{Proof.} Maximization of (1) with the calibrated penalty gives
\[
u_e(x)=\log\sum_a p_e(a\mid x)
\exp\{w(x,a)+\gamma_e(P_eu_e)(x,a)\},\qquad
\ell_e=w-B_eu_e.
\tag{5}
\]
Indeed, subtracting the objective in scaled units from the log normalizer gives the KL divergence to the normalized exponential law. Conversely, if $w=\ell_e+B_eu_e$, normalization of $\pi_e$ gives the first equation in (5). The log normalizer is 1-Lipschitz in the sup norm, so the discounted fixed point is unique and the observed policy is optimal. Eliminating $u_e$ gives (4). The nullspace is $\bigcap_e\operatorname{im}B_e$, which contains $\mathbf1_M$ since $B_e\mathbf1_n=(1-\gamma_e)\mathbf1_M$. This proves the criterion. $\square$

Every $B_e$ is injective since $B_eu=0$ implies $\|u\|_\infty\le\gamma_e\|u\|_\infty$. Thus for two environments
\[
\operatorname{rank}[B_1\ B_2]
=2n-\dim(\operatorname{im}B_1\cap\operatorname{im}B_2).
\]
The criterion becomes exactly the rank $2n-1$ test of \cite[Theorem 3]{R} in the common-action setting. Known references shift the data by $-\log p_e$ without changing this test. In \cite[Proposition 5]{I1} the analogous projection eliminates constraint multipliers. Here it eliminates discounted values.

\section{Designing observations for stable recovery}

\subsection{Identification by design}

\textbf{Proposition 3 (action-independent first kernel).} Let $E=2$ and suppose $P_1(\cdot\mid x,a)=P_1(\cdot\mid x)$ for all actions. Let $D_2$ have rows $P_2(\cdot\mid x,a)-P_2(\cdot\mid x,a')$ for all distinct same-state pairs. With no such pairs we take $\ker D_2=\mathbb R^n$. Then
\[
\ker A=B_2(\ker D_2).
\tag{6}
\]
Consequently consistent observations identify $w$ modulo constants exactly when $\ker D_2=\operatorname{span}\{\mathbf1_n\}$.

\textbf{Proof.} With $T_1$ the state transition matrix of the first kernel, $I-\gamma_1T_1$ is invertible by the geometric series. Thus $\operatorname{im}B_1$ consists of all state-only rewards. The vector $B_2u$ is state-only exactly when $D_2u=0$, since $\gamma_2>0$. Now use injectivity and $B_2\mathbf1_n=(1-\gamma_2)\mathbf1_M$. $\square$

\textbf{Cycle reconstruction.} In environment 2 let each state admit a stay action and a move to its successor $x^+$ on one directed cycle. Equation (6) forces the potential to be constant around the cycle. Write $\Delta_{\rm act} z(x)=z(x,\mathrm{move})-z(x,\mathrm{stay})$. Then
\[
\Delta_{\rm act}\ell_2(x)-\Delta_{\rm act}\ell_1(x)=\gamma_2[u_2(x^+)-u_2(x)].
\]
For consistent data these increments sum to zero. Fix one value, integrate along the cycle, and substitute into $w=\ell_2+B_2u_2$. For exactly these two actions the zero-sum condition is also sufficient. The constructed $w$ satisfies the second environment by definition, and $w-\ell_1$ has zero action difference at each state, hence belongs to $\operatorname{im}B_1$. With extra actions, check (4) for the full data.

\textbf{Two discounts instead of two kernels.} Use the same stay and move dynamics twice with distinct discounts $\gamma,\gamma'$ in $(0,1)$, as in the setting of \cite[Corollary 5]{R}. If $B_\gamma u=B_{\gamma'}u'$, the stay action gives $u'=(1-\gamma)u/(1-\gamma')$. Taking action differences then gives $(\gamma-\gamma')[u(x^+)-u(x)]=0$. Thus only constant ambiguities survive.

\newpage
\subsection{Sensitivity to policy errors}

Cao et al. \cite[Remark 4]{CCS} relate numerical stability to the nonzero singular values of their two-environment system. Here we measure absolute error using the smallest singular value of the projected system after centering.

\textbf{Corollary 4 (observation error).} Assume exact calibration of the shape, known kernels and references, $M>1$, and the rank condition. Center $w$ to have zero sum and write $\sigma=\sigma_{\min}(A\vert_{\mathbf1_M^\perp})$. If $\widehat w$ minimizes the perturbed squared residual in (4) on the same subspace, then
\[
\|\widehat w-w\|_2\le
\frac{(\sum_e\|\widehat\ell_e-\ell_e\|_2^2)^{1/2}}{\sigma}.
\tag{7}
\]
Indeed, the restricted pseudoinverse has norm $1/\sigma$ and the projectors contract Euclidean norms. If every true policy entry is at least $\pi_{\min}>0$ and the entrywise errors are bounded by $\varepsilon<\pi_{\min}$, the mean value theorem bounds each log error by $\varepsilon/(\pi_{\min}-\varepsilon)$. Hence the right side is at most $\sqrt{EM}\,\varepsilon/[(\pi_{\min}-\varepsilon)\sigma]$. This bound concerns scaled rewards and excludes errors in (3).

\subsection{Cycle versus uniform reset}

The principal angles between shaping spaces also enter the transfer analysis of \cite[Theorem 3.10]{SK24}. For (7) we can evaluate the relevant angle exactly. Consider the setting of Proposition 3 with $n\ge2$ and exactly two actions. In environment 2 the first action stays and the second follows a matrix $T$. Set $g=\gamma_2$, $d=1-g$ and $z_n=\sin^2(\pi/n)$.

\textbf{Proposition 5 (exact conditioning).} If $T$ moves to the successor on a single cycle, then
\[
\sigma_{\rm cycle}^2
=1-\sqrt{1-\frac{g^2 z_n}{d^2+2g z_n}},
\qquad
\sigma_{\rm cycle}\sim\frac{\pi g}{\sqrt2\,d\,n}
\quad(n\to\infty,\ g\text{ fixed}).
\tag{8}
\]
If $T=\mathbf1_n\mathbf1_n^\top/n$ resets uniformly, then
\[
\sigma_{\rm reset}^2=1-\frac{d+1}{\sqrt{2(d^2+1)}}>0.
\tag{9}
\]
Neither expression depends on the first discount or the first state transition matrix.

\textbf{Proof.} Both choices of $T$ fix only constant vectors, so (6) gives identification. Order coordinates by action. Both matrices are normal. In a unitary eigenbasis for $T$ (Fourier modes for the cycle), each eigenvector with eigenvalue $\eta$ gives a two-dimensional block. The two images in that block are lines generated by $(1,1)$ and $(d,1-g\eta)$. Complexification preserves singular values. The sum $A^*A=Q_1+Q_2$ on this block has trace two and determinant $1-C_\eta^2$, where
\[
C_\eta=\frac{|d+1-g\eta|}{\sqrt{2(d^2+|1-g\eta|^2)}}.
\]
Indeed each projector is the identity minus the outer product of a normalized line generator with its adjoint. The eigenvalues are $1\pm C_\eta$. In the constant mode centering removes the zero eigenvalue and leaves the eigenvalue $2$.

For the cycle, $\eta=e^{2\pi i k/n}$, $1\le k<n$. With $z=\sin^2(\pi k/n)$, direct subtraction gives $1-C_\eta^2=g^2z/(d^2+2gz)$. This increases with $z$, so the smallest restricted eigenvalue occurs at $z_n$. Expanding the square root gives (8). For reset every nonconstant mode has $\eta=0$, giving (9). $\square$

\newpage
\textbf{Finite-size crossover.} The cycle has a smaller inverse norm precisely when
\[
\sigma_{\rm cycle}>\sigma_{\rm reset}
\quad\Longleftrightarrow\quad
\sin^2(\pi/n)>\frac{d}{2(1+d)}.
\tag{10}
\]
Indeed, compare $1-C_\eta^2$ at the worst cycle mode with $g^2/[2(1+d^2)]$ for reset. Clearing positive denominators gives $2z_n(1+d^2-g)>d^2$, and $1+d^2-g=d(1+d)$. Equality gives a tie. Since the threshold is strictly below $1/4$, the cycle wins for $2\le n\le6$ at every allowed discount. The real-valued crossover is $\pi/\arcsin\sqrt{d/[2(1+d)]}\sim\pi\sqrt{2/d}$ as $d\downarrow0$.

By Proposition 5, the inverse norm in (7) grows linearly on the cycle at fixed discount. Reset keeps that norm bounded independently of $n$. This comparison holds for a fixed aggregate log-error budget. For entrywise log errors bounded by $\epsilon_\ell$, (7) gives
\[
\|\widehat w-w\|_2\le 2\sqrt n\,\epsilon_\ell/\sigma,\qquad
\|\widehat w-w\|_2/\sqrt M\le\sqrt2\,\epsilon_\ell/\sigma.
\]
For fixed $\epsilon_\ell$ and $g$, the Euclidean upper bounds grow as $n^{3/2}$ for the cycle and $n^{1/2}$ for reset. The corresponding root-mean-square bounds grow linearly and remain constant, respectively. The fixed-discount qualification also matters. If $1-g=o(1/n)$, (8) gives $\sigma_{\rm cycle}^2\to1-1/\sqrt2$.

\subsection{Conditioning with two discounts}

For the same two-action cycle at distinct discounts $g,g'\in(0,1)$, write $d'=1-g'$ and $z(k)=\sin^2(\pi k/n)$. Then
\[
\sigma^2=1-\sqrt{1-\min_{1\le k<n} \Phi(z(k))},\qquad
\Phi(z)=\frac{(g-g')^2z}{(d^2+2gz)(d'^2+2g'z)}.
\tag{11}
\]
Indeed the block generators are $(d,1-g\eta)$ and $(d',1-g'\eta)$. Their determinant is $(g'-g)(1-\eta)$, and dividing its squared modulus by the product of squared norms gives $\Phi$. The constant block behaves as in Proposition 5. The derivative of $\Phi$ has the sign of $d^2d'^2-4gg'z^2$, so only the smallest and largest available $z$ need comparison. For fixed distinct discounts, the minimum eventually occurs at $z_n$ and
\[
\sigma\sim\frac{\pi|g-g'|}{\sqrt2\,dd'n}.
\]
At fixed $n$ and interior $g$, taking $g'$ close to $g$ preserves identification until equality but makes inversion arbitrarily sensitive.

\section{Finite horizons and recurrent calibration}

\subsection{Finite horizons}

For related linear characterizations of finite-horizon reward identification see \cite{S}. With zero terminal value, complete unconstrained policies and arbitrary time-dependent rewards, the finite-horizon version of (5) is
\[
w_t(x,a)=\ell_t(x,a)+u_t(x)-\gamma(P_tu_{t+1})(x,a),
\quad 0\le t<N,\qquad u_N=0.
\tag{12}
\]
Here $P_t$ acts by conditional expectation as in Section 1 and $\ell_t$ uses the reference at time $t$. Any choice of $u_0,\ldots,u_{N-1}$ gives compatible rewards by normalization and backward induction. If one scaled reward $w_t(x,a_0)$ is known at each state and time, (12) first determines $u_t(x)$ from $u_{t+1}$ and that anchor, then all remaining rewards at time $t$.

\newpage
\subsection{A false negative under recurrence}

Consider a decision state with $s=(-1,0,1)$, target zero, zero immediate action rewards and $0<\gamma<1$. The middle action returns to the same state, where the same reference and constraint apply on every visit. Both outer actions enter a zero-value absorbing state. The effective contrast is $K(p)=-\gamma V_p$.

For unit KL cost, if $p$ satisfies the mean constraint, playing $p$ gives the maximal value zero. Otherwise the minimum immediate KL cost on the slice is strictly positive and future returns are nonpositive. Thus $V_p<0$. At the KL projection the derivative of the cost along $v$ vanishes, whereas $K(p)>0$. The projection cannot be optimal. This is a false negative for a KL cost. The next result rules out a unique match throughout this model for every finite convex generator, even if the test uses only references of negative mean.

\subsection{Classification without smoothness}

\textbf{Proposition 6.} In the recurrent model of Section 5.2 the following conditions are equivalent.

\begin{enumerate}
\setlength{\itemsep}{0pt}
\item The KL projection $q^*(p)$ is optimal for every positive reference $p$.
\item It is optimal for every positive reference satisfying $p^\top s<0$.
\item The generator has the form $f(u)=\kappa(u-1)$ for some $\kappa\in\mathbb R$.
\end{enumerate}

In particular, even the one-sided family cannot consist entirely of unique optima.

\textbf{Proof.} Condition 1 implies 2 by restriction. Under condition 3 the divergence vanishes, so every feasible law ties and condition 1 follows. We prove that 2 implies 3. We use two limits of the same stationarity condition. First we shrink the tilt to rule out a corner at 1. Then we hold the tilt fixed and shrink the outer masses.

\textbf{Step 1. Symmetry.} Write $q=(t,1-2t,t)$ for $0<t<1/2$, where $t$ now denotes mass. For $\theta>0$ use $p_i=q_i e^{-\theta s_i-y}$ with
\[
\chi_\theta=\cosh\theta-1,\qquad y=\log(1+2t\chi_\theta).
\]
Then $q=q^*(p)$ and $p^\top s=t e^{-y}(e^{-\theta}-e^\theta)<0$. Hence condition 2 applies for every pair $(t,\theta)$ used below. Put $D=D_f(q\Vert p)$ and $b=\gamma/(1-\gamma)>0$. By (1) the effective contrast is
\[
K(p)=-\gamma V_p=\frac{bD}{1+2bt}.
\tag{13}
\]
At fixed $t$, as $\theta\downarrow0$ this tends to zero by continuity. The right side of (2) converges to the singleton $-J/2$ as in Theorem 1. Hence $J=0$. Subtracting $f'(1)(u-1)$ from the generator, we may assume $f'(1)=0$, so $f\ge0$.

Let $G(x)=f'_+(e^x)$ and $F(x)=e^{-x}f(e^x)$. The function $G$ is nondecreasing and $F$ is continuous. Define
\[
H_\theta(y)=\tfrac12[F(y+\theta)+F(y-\theta)].
\]
Direct substitution gives $D=(1-2t)F(y)+2tH_\theta(y)$. At fixed $\theta$, let $t\downarrow0$. Then $D\to0$ and all three log ratios approach their limits from above. The log ratios are $y-\theta,y,y+\theta$ in action order. Taking the right limits of the subgradients in (2) gives $G(\theta)+G(-\theta)=0$. A right-continuous odd function is also left-continuous, so $G$ is continuous everywhere and $f$ is differentiable. In particular $F'=G-F$.

\textbf{Step 2. Regularity away from zero.} For fixed $\theta>0$ we can choose any $0<y<\log\cosh\theta$ by taking $2t=(e^y-1)/\chi_\theta$. By oddness, (2) becomes
\[
\frac{G(\theta+y)-G(\theta-y)}{2}
=G(y)+K(p).
\tag{14}
\]
\newpage
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\parskip}{2pt}
Write $H(\theta)=H_\theta(0)$. Since $F(0)=F'(0)=0$, (13) gives
\[
K(p)/y\longrightarrow bH(\theta)/\chi_\theta
\]
uniformly for $\theta$ in any nondegenerate compact interval $[\theta_1,\theta_2]\subset(0,\infty)$. Indeed $\chi_\theta$ stays bounded away from zero there, $2t/y\to1/\chi_\theta$ uniformly, and $H_\theta(y)\to H(\theta)$ uniformly.

Choose $0<y<\log\cosh\theta_1$. Then (14) holds throughout the interval with the same $y$, and $\theta-y>0$ since $\log\cosh\theta_1<\theta_1$. Divide (14) by $y$ and integrate in $\theta$ over this interval. The integral on the left tends to $G(\theta_2)-G(\theta_1)$ by cancellation of the overlapping intervals and continuity at the endpoints. Consequently the remaining term $(\theta_2-\theta_1)G(y)/y$ has a finite limit. Since $\theta_2>\theta_1$, the limit $L=\lim_{y\downarrow0}G(y)/y$ exists. Applying the identity on every such interval gives
\[
G(\theta_2)-G(\theta_1)=\int_{\theta_1}^{\theta_2}
\left(L+\frac{bH(\theta)}{\cosh\theta-1}\right)d\theta .
\]
Thus $G'(\theta)=L+bH(\theta)/\chi_\theta$ on the positive half-line. Since $F$ is continuously differentiable, $G$ is twice continuously differentiable there.

\textbf{Step 3. The second-order identity.} At each fixed $\theta>0$, the left side of (14) equals $yG'(\theta)+o(y^2)$. Also $F(y)=Ly^2/2+o(y^2)$ by $F'=G-F$ and $F(y)=o(y)$. Oddness of $G$ gives $H_\theta'(0)=-H(\theta)$, with the derivative taken in $y$. Using $2t=(y+y^2/2+o(y^2))/\chi_\theta$ yields
\[
\begin{aligned}
D&=\frac{H(\theta)}{\chi_\theta}y+
\left(\frac L2-\frac{H(\theta)}{2\chi_\theta}\right)y^2+o(y^2),\\
K(p)&=\frac{bH(\theta)}{\chi_\theta}y+
\left[\frac{bL}{2}-\frac{bH(\theta)}{\chi_\theta}
\left(\frac12+\frac{b}{\chi_\theta}\right)\right]y^2+o(y^2).
\end{aligned}
\]
Substituting in (14) therefore gives
\[
\lim_{y\downarrow0}\frac{G(y)-Ly}{y^2}
=-\frac{bL}{2}+\frac{bH(\theta)}{\chi_\theta}\left(\frac12+\frac{b}{\chi_\theta}\right).
\tag{15}
\]
In particular $H(\theta)(\chi_\theta+2b)/\chi_\theta^2$ is constant for $\theta>0$.

\textbf{Step 4. Vanishing.} Write $H(\theta)=\varkappa\chi_\theta^2/(\chi_\theta+2b)$ with $\varkappa\ge0$. Oddness gives $G(y)=Ly+o(|y|)$ on both sides of zero. Since $F'(0)=F(0)=0$, the identity $F'=G-F$ gives $F'(y)=Ly+o(|y|)$. Integrating from zero and averaging the two signs yields $H(\theta)=L\theta^2/2+o(\theta^2)$. The explicit form is $O(\theta^4)$, forcing $L=0$.

Now $G'(\theta)=b\varkappa\chi_\theta/(\chi_\theta+2b)=O(\theta^2)$ by Step 2. Since $G(0)=0$, the mean value theorem gives $G(y)=O(y^3)$ as $y\downarrow0$. The left side of (15) is therefore zero, whereas its right side is $b\varkappa/2$. Since $b>0$, we obtain $\varkappa=0$. Since $F\ge0$ and $H=0$, $F$ vanishes everywhere. Undoing the affine normalization proves the claim. $\square$

\section{Scope}\small

The first stage tests the shared cost shape through an infinite family of constrained responses. Equal terminal rewards remove the unknown contrast. With unknown rewards, rejection can reflect a nonzero contrast even in the absence of recurrence. Section 2.3 describes how a fixed nonzero contrast can still permit calibration. The optional bonus determines a scale only after the shape has been established. The second stage uses complete unconstrained policies, known references and known kernels. Under the rank condition it recovers $r/c$ up to a constant, or $r$ up to a constant with the bonus measurement. The static analysis in \cite{I2} gives stability bounds under curvature and response assumptions and studies finite-design estimation with normalized monotone splines. A fixed contrast permits the same static reduction at the calibration node. We have not propagated those estimation errors through the dynamic recovery equations. Proposition 6 uses the equality of the two outer masses to obtain oddness in Step 1. Its conclusion is restricted to the stated return structure, symmetric statistic, zero target and zero immediate rewards. We do not address asymmetric sites, nonzero targets or nonzero rewards in that classification.

\section*{AI assistance}
{\small OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments and drafted and revised the manuscript. Google Gemini 3.1 Pro and Anthropic Claude Opus 5.6 reviewed five successive drafts. Claude Opus 5.6 also proposed the bonus measurement, the action-independent kernel criterion, the two-discount construction, the cycle conditioning calculation and the local recurrent obstruction. The second review by Claude Opus 5.6 suggested the finite-size comparison, the dense-test argument, the two-discount formula and the differentiability argument at 1. ChatGPT extended the latter argument to the full convex classification in Proposition 6. In the third review Claude Opus 5.6 identified the one-sided sufficiency of negative-mean references in that proof. The fourth review by Claude Opus 5.6 suggested the connections to one-sided tests and nonzero contrasts in Sections 2.2 and 2.3.\par}

\newpage
\begin{thebibliography}{SK24}
\small\raggedright

\bibitem[AS]{AS} K. Amin and S. Singh, \href{https://arxiv.org/abs/1601.06569}{Towards resolving unidentifiability in inverse reinforcement learning}, arXiv:1601.06569 (2016).

\bibitem[CCS]{CCS} H. Cao, S. N. Cohen and L. Szpruch, \href{https://arxiv.org/abs/2106.03498}{Identifiability in inverse reinforcement learning}, NeurIPS 34 (2021).

\bibitem[GSP]{GSP} M. Geist, B. Scherrer and O. Pietquin, \href{https://proceedings.mlr.press/v97/geist19a.html}{A theory of regularized Markov decision processes}, ICML, PMLR 97 (2019), 2160--2169.

\bibitem[H]{H} E. Kato, \href{https://hexagonmath.org/2612.10586v2}{Characterizing relative entropy by one fixed three-point moment constraint}, Hexagon 2612.10586v2 (2026).

\bibitem[I1]{I1} E. Kato, \href{https://hexagonmath.org/2612.10978v2}{Identifying rewards and information costs from constrained choice}, Hexagon 2612.10978v2 (2026).

\bibitem[I2]{I2} E. Kato, \href{https://hexagonmath.org/2612.11147v2}{Stability of KL choice and finite-design estimation of information costs under a three-point mean constraint}, Hexagon 2612.11147v2 (2026).

\bibitem[NHR]{NHR} A. Y. Ng, D. Harada and S. Russell, \href{https://wordpress.andrewng.org/index.php/publication/policy-invariance-under-reward-transformations-theory-and-application-to-reward-shaping/}{Policy invariance under reward transformations: Theory and application to reward shaping}, ICML (1999), 278--287.

\bibitem[R]{R} P. Rolland, L. Viano, N. Sch\"{u}rhoff, B. Nikolov and V. Cevher, \href{https://arxiv.org/abs/2209.10974}{Identifiability and generalizability from multiple experts in inverse reinforcement learning}, NeurIPS 35 (2022).

\bibitem[SK23]{SK23} A. Schlaginhaufen and M. Kamgarpour, \href{https://proceedings.mlr.press/v202/schlaginhaufen23a.html}{Identifiability and generalizability in constrained inverse reinforcement learning}, ICML, PMLR 202 (2023), 30224--30251.

\bibitem[SK24]{SK24} A. Schlaginhaufen and M. Kamgarpour, \href{https://arxiv.org/abs/2406.01793v2}{Towards the transferability of rewards recovered via regularized inverse reinforcement learning}, NeurIPS 37 (2024).

\bibitem[S]{S} M. L. Shehab, A. Aspeel, N. Arechiga, A. Best and N. Ozay, \href{https://proceedings.mlr.press/v242/shehab24a.html}{Learning true objectives: Linear algebraic characterizations of identifiability in inverse reinforcement learning}, L4DC, PMLR 242 (2024), 1266--1277.

\bibitem[V]{V} V. Villin, T. Freihaut, A. Schlaginhaufen, C. Dimitrakakis, M. Kamgarpour and G. Ramponi, \href{https://arxiv.org/abs/2611.03296}{Inferring transferable rewards via active inverse reinforcement learning}, arXiv:2611.03296 (2026).

\end{thebibliography}
\end{document}